\ifdefined\pdftrailerid\pdftrailerid{}\fi 
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.28in,textheight=8.93in,centering,headheight=14pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz,microtype,fancyhdr}
\definecolor{ink}{HTML}{18354E}
\definecolor{accent}{HTML}{006864}
\definecolor{light}{HTML}{EBF4F3}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfdisplaydoctitle=true,
 pdftitle={Termwise cuts for diagonal tensors with two simultaneous errors},
 pdfauthor={Yu Masumoto},pdfsubject={Three-edge networks on a square},
 pdfkeywords={diagonal tensor, partition rank, arithmetic tensor geometry, edge coloring}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Om}{\Omega_k}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathcal C}
\newcommand{\absmin}{m_{\mathrm{abs}}}
\newcommand{\obsmin}{m_{\mathrm{obs}}}
\newcommand{\ff}[1]{\left\|#1\right\|_{\mathrm F}}
\newcommand{\cutset}{\mathcal A_{xy}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\flatA}{\operatorname{Flat}}
\newcommand{\rhom}{\rho_{b,q}(d,\eta)}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\atglink}{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}
\newcommand{\sqlink}{https://github.com/masmt555/sharing-a-difference-on-a-square/blob/6d1b2cc9825ac0671010851e04949b3d7d31d34f/paper/sharing-a-difference.tex}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Termwise cuts for diagonal tensors\\[3pt]
with two simultaneous errors\par}
\vspace{11pt}
{\large Yu Masumoto\par}
\vspace{3pt}
{\small 27 December 2026\par}
\end{center}
\vspace{4pt}
\begin{abstract}
We study sums of tensor networks that approximate a diagonal tensor
up to a small Frobenius error and an entrywise multiple of $2^q$.
Only the sum must lie on a dyadic grid. We show that each summand can be
charged its own cheapest cut separating two fixed terminals. One common
integer contraction sends the target to an identity matrix and retains
the error bounds. On a square this determines the minimum number of
terms when each term may omit a different side. For a three-symbol
type of length $3k$ and side dimensions at most $\binom{3k}{k}$, the
minimum is asymptotic to $\binom{2k}{k}$ as both relative error and
the ratio of denominator bits to $q$ vanish. The same asymptotic formula holds
when the active sides must carry three prescribed observations.
\end{abstract}

\section{Introduction}\label{sec:intro}
A cut $A\mid A^c$ turns a tensor $T$ into a matrix $\flatA_A(T)$
by using the labels on $A$ as row indices. Fixing the wire labels
that cross the cut bounds the rank by the product of their alphabet
sizes, called the cut capacity. For a sum of networks
there is a choice of order. One may fix a cut, add the capacities,
and then minimize. Could one minimize separately in each term?
A square shows why this matters. Every path obtained by deleting one
side has a low-rank endpoint, but four such paths need not share one.
The separate cut tests can accept three terms where the true minimum
grows exponentially.

The question arose in a construction for sharing a difference word.
The earlier square paper \cite[\S4]{square} determined the exponent
$2/3$ in the exact case and with a Frobenius error alone. For simultaneous
errors it gave a lower exponent of $1-\tfrac12\log_2 3$ and left a gap. The exponent measures the base-two logarithm of
the number of summands divided by word length.
An orthogonal projection that removes low-rank slices can destroy the
divisibility of the other error.

We close the gap by leaving two opposite outputs free. We contract all
other outputs against independent sign vectors and correct the row signs.
Every cut separating the free outputs then bounds the rank of the
\emph{same matrix}. In particular, for a fixed pair $x,y$ we obtain
\[
 (1-o(1))d\ \le\ \sum_j\min_{A:\,x\in A,\,y\notin A}
                    \rk\flatA_A(T_j)
\]
for a diagonal of size $d$ in the regime above. The finite statement
transfers any applicable identity-matrix bound. We use the one from
arithmetic tensor geometry \cite[Theorem 2.1]{atg}. We give a self-contained proof of the main result, including
the asymptotic observation count. A quantitative remainder follows
from a stronger hypergraph edge-coloring theorem.

\newpage
\section{Three sides of a square}\label{sec:model}
Write $[d]=\{1,\dots,d\}$. All ranks are over $\C$ and logarithms
are to base two unless indicated. On a finite set $V$ with $|V|\ge 2$ the target is
$W_d=\sum_{i=1}^d\bigotimes_{v\in V}e_i$. Thus $\ff{W_d}=\sqrt d$.
We require, for integers $b\ge0$, $q\ge1$ and real $0\le\eta<1$,
\begin{equation}\label{eq:errors}
 W_d=Z+G+L,\quad Z=\sum_{j=1}^m T_j,\quad
 Z\in2^{-b}\Z,\quad G\in2^q\Z,\quad \ff L\le\eta\sqrt d .
\end{equation}
Lattice conditions are entrywise. The real residual $L$ is automatically
dyadic. The terms can have arbitrary complex entries. There is no bound
on $\ff G$, and integrality is imposed only as displayed.

\medskip
\noindent\begin{minipage}[c]{.34\linewidth}
\centering
\begin{tikzpicture}[scale=.95,terminal/.style={circle,draw=accent,thick,fill=light,inner sep=3.6pt},
other/.style={circle,draw=ink,inner sep=3.6pt}]
\node[terminal] (x) at (0,2.1) {$0$};
\node[other] (u) at (2.55,2.1) {$1$};
\node[terminal] (y) at (2.55,0) {$2$};
\node[other] (v) at (0,0) {$3$};
\draw[ink,thick] (x)--node[above]{$r_0$}(u)--node[right]{$r_1$}(y)--node[below]{$r_2$}(v)--node[left]{$r_3$}(x);
\draw[accent,densely dotted,thick] (x)--(y);
\end{tikzpicture}

{\footnotesize The dotted line marks the\\ retained pair, with no wire.}
\end{minipage}\hfill
\begin{minipage}[c]{.63\linewidth}
On the square, side $e$ joins $e$ to $e+1$ modulo four.
In term $j$ it carries an independent identity tensor of
dimension $r_e=r_{je}$. Each vertex applies a linear map to its
two input legs. Writing $a_v$ for the output vector on an input
basis element gives
\[
 T_j=\sum_{t_0,\ldots,t_3}\ \bigotimes_{v=0}^3
                  a_v(t_{v-1},t_v),\qquad t_e\in[r_e].
\]
All maps may depend on $j$. We count summands.
\end{minipage}

\medskip
The \emph{three-side condition} requires $1\le r_{je}\le N$ and,
for every $j$, some $r_{je}=1$. All four missing-side types are allowed.
A term may omit several sides. Define
\begin{equation}\label{eq:F}
 F=F(\eta,b,q)=(1-\eta^2)
   \frac{q-\log_2(1+\eta/\sqrt{1-\eta^2})}{q+b}.
\end{equation}
For the word problem put $k\ge1$ and
\begin{equation}\label{eq:dimensions}
 n=3k,\qquad N=\binom{3k}{k},\qquad K=\binom{2k}{k},\qquad d=NK .
\end{equation}
Let $\absmin$ be the minimum under \eqref{eq:errors} and the three-side
condition. Let $\obsmin$ impose in addition the observation and support
conditions of Section~\ref{sec:obs}. We suppress the parameters $k,b,q,\eta$.

\begin{theorem}[Square]\label{thm:square}
For arbitrary $d,N\ge1$, every three-side decomposition satisfies
\begin{equation}\label{eq:main}
 Fd\le \sum_{j=1}^m \min\{r_{j3}r_{j0},r_{j1}r_{j2}\}\le mN .
\end{equation}
For \eqref{eq:dimensions}, $\absmin=K$ if $\eta=0$, even with the
divisible error. Along every sequence with $\eta\to0$ and $b/q\to0$,
\[
 \absmin\sim\obsmin\sim K,\qquad
 \lim_{k\to\infty}\frac{\log_2\absmin}{3k}
 =\lim_{k\to\infty}\frac{\log_2\obsmin}{3k}=\frac23 .
\]
\end{theorem}
There is no growth assumption on $m$. The first inequality in
\eqref{eq:main} also holds without the cap or an omitted side.

\newpage
\section{The matrix estimate}\label{sec:matrix}
Let $\rho=\rhom$ be the minimum rank of a real $d\times d$ matrix $B$
in a decomposition
\begin{equation}\label{eq:matrix}
 I_d=B+H+E,\qquad B\in 2^{-b}\Z,\quad H\in 2^q\Z,\quad
 \ff E\le\eta\sqrt d .
\end{equation}
This minimum exists since $B=I_d$ is feasible. It is positive, since
each diagonal entry of $I_d-H$ has absolute value at least one.
Ranks of real matrices agree over $\mathbb R$ and $\C$ by the minor
criterion. We recall the identity case of the two-error rank theorem
and give the proof to specify the finite loss.

\begin{lemma}[OpenAI {\cite[Theorem 2.1]{atg}}]\label{lem:atg}
Under the assumptions of \eqref{eq:matrix}, $\rho\ge Fd$.
\end{lemma}
\begin{proof}
Set $R=\rk B$, $M=B+H=I_d-E$ and $s=\rk M$. On the kernel of $M$
the map $E$ is the identity. Completing an orthonormal basis of that
kernel yields
\[
 d-s\le\ff E^2\le\eta^2d,\qquad s\ge(1-\eta^2)d>0 .
\]
If $F\le0$ the claim is immediate. If $R\ge s$, use $F\le1-\eta^2$.
Assume henceforth that $F>0$ and $R<s$.

Take a nonsingular $s$-rowed square submatrix $M'$ of $M$.
Expand its determinant multilinearly in the columns of $B$ and $H$.
A term using $t>R$ columns from $B$ vanishes, since restricting to
the selected rows preserves linear dependence. With $t\le R$ such
columns, the determinant belongs to $2^{q(s-t)-bt}\Z$. All terms
therefore belong to $2^{q(s-R)-bR}\Z$, including when the exponent
is negative. Nonvanishing implies
\[
 2^{q(s-R)-bR}\le |\det M'|
       \le\left(\frac{\ff{M'}}{\sqrt{s}}\right)^s
       \le\left(1+\eta\sqrt{d/s}\right)^s .
\]
The middle inequality is AM--GM for the squared singular values.
For the last, the corresponding submatrix of $I_d$ has norm at most
$\sqrt s$, even when the row and column sets differ. Taking logarithms
gives
\[
 (b+q)R\ \ge\ s\left(q-\log_2(1+\eta\sqrt{d/s})\right).
\]
The parenthesis is at least
$q-\log_2(1+\eta/\sqrt{1-\eta^2})>0$. Substituting the lower bound for $s$
also outside the parenthesis proves the lemma.
\end{proof}

\paragraph{Integer sums.}
For $b=0$ the exact value is
$\rho_{0,q}(d,\eta)=\lceil(1-\eta^2)d\rceil$, a special case of
Nilsson \cite[Theorem 1]{nilsson}. Indeed $E$ is integral, so at most
$\lfloor\eta^2d\rfloor$ rows meet its support. On the untouched indices
the principal submatrix of $B$ equals the identity modulo two, and
has odd determinant. Keeping exactly $\lceil(1-\eta^2)d\rceil$ diagonal units attains it. If $\eta=0$, then $B=I_d-H$ is automatically
integral for every $b$, so $\rho=d$. Reduction modulo two here uses
the given divisibility of $H$. It cannot certify divisibility by $2^q$
for arbitrary $q$.

If $H=0$, the kernel argument alone gives $R\ge(1-\eta^2)d$.
For the simultaneous errors we also give a sharper, positive
coefficient due to Feng in Section~\ref{sec:finite}.

\newpage
\section{One contraction for all separating cuts}\label{sec:cuts}
Fix $x\ne y$ in $V$ and put $\cutset=\{A\subset V\mid x\in A,\ y\notin A\}$.
The matrix $\flatA_A(T)$ groups the indices in $A$ into rows and the
remaining indices into columns. A graph term is the result of placing
one independent shared index on each edge of a finite undirected graph
on $V$, followed by local linear maps to $\C^d$. The graph can depend
on $j$. Write $\partial_j A$ for its edges crossing the cut.

\begin{theorem}[Termwise separating cuts]\label{thm:cuts}
For any tensors satisfying \eqref{eq:errors},
\begin{equation}\label{eq:term}
 Fd\ \le\ \rho\ \le\ \sum_{j=1}^m\min_{A\in\cutset}
                      \rk\flatA_A(T_j).
\end{equation}
For graph terms the last sum is at most
$\sum_j\min_{A\in\cutset}\prod_{e\in\partial_j A}r_{je}$, with
empty product one.
\end{theorem}
\begin{proof}
For $v\in U=V\setminus\{x,y\}$ and $a\in[d]$ take mutually independent
uniform signs $\epsilon_{v,a}$. Set
$s(u)=\prod_{v\in U}\epsilon_{v,u_v}$ for $u\in[d]^U$ and
$c_i=\prod_{v\in U}\epsilon_{v,i}$. Write the input indices in order
$x,y,U$ and define
\begin{equation}\label{eq:contract}
 \op(T)_{i\ell}=c_i\sum_{u\in[d]^U}s(u)\,T_{i,\ell,u}.
\end{equation}
Every realization gives $\op(W_d)=I_d$, because the surviving
diagonal coefficient is $c_i^2$. Integer coefficients preserve both
lattices in \eqref{eq:errors}. In a squared entry the row sign cancels
before averaging. Independence across vertices and labels gives
\[
 \E[s(u)s(u')]=\prod_{v\in U}\ind_{\{u_v=u'_v\}},\qquad
 \E\ff{\op(L)}^2=\sum_{i,\ell,u}|L_{i,\ell,u}|^2=\ff L^2 .
\]
Choose one realization for which $\ff{\op(L)}\le\eta\sqrt d$.
Use this same realization for all summands and both errors.
The averaging proves existence and introduces no denominators.
Equation \eqref{eq:matrix} now holds with $B=\op(Z)$, $H=\op(G)$
and $E=\op(L)$.

For each $A\in\cutset$, contract the legs in $A\setminus\{x\}$ on
the row side of the flattening, and those in $A^c\setminus\{y\}$ on
the column side. Multiplying row $i$ by $c_i$ gives \eqref{eq:contract}
exactly. Thus every one of these cuts bounds $\rk\op(T_j)$ for the
same realization. Subadditivity gives
\[
 \rho\le\rk\op(Z)\le\sum_j\rk\op(T_j)
               \le\sum_j\min_{A\in\cutset}\rk\flatA_A(T_j).
\]
For a graph term, fix all crossing labels. Summing the internal labels
separately on the two sides produces an outer product. The number of
assignments bounds the rank, as in \cite[Lemma 3.6]{cui}.
Lemma~\ref{lem:atg} supplies the remaining inequality.
\end{proof}

The contraction is a test applied to the proposed sum. It supplies no
extra resource to the network. Its signs may depend on $L$, while
the rank inequalities hold for every choice of signs. One may maximize
the resulting bound over terminal pairs. The pair must be fixed
throughout each sum over $j$.

\newpage
\section{Consequences for the square}\label{sec:consequences}
For $x=0$, $y=2$ a separating cut selects one edge on each of the
paths $0,1,2$ and $0,3,2$. Every such choice occurs. Omitting the
term index, its minimum capacity is
\[
 \min(r_0,r_1)\min(r_2,r_3)
 \ \le\ \min(r_3r_0,r_1r_2).
\]
The right side uses just the cuts isolating $0$ and $2$. Every missing
side meets one of these vertices, so under the cap the right side is
at most $N$. This proves \eqref{eq:main} and, more precisely,
$\rho\le mN$. The same $mN$ bound holds for any cycle with a missing
edge in each term. The remaining graph is a forest, in which at most one
edge need be cut to separate two vertices.

\paragraph{A shorter square proof and its limits.}
For the two isolating cuts alone one can use independent signs
$s_{uv}$ indexed by \emph{pairs} and take
\begin{equation}\label{eq:pair}
 \op_s(T)_{i\ell}=s_{ii}\sum_{u,v}s_{uv}T_{iu\ell v}.
\end{equation}
The diagonal and second-moment calculations still hold. Both contracted
legs lie on the same side of each isolating cut, so the contraction
acts by a matrix on that side, followed by a row sign. This is the
version formalized in Lean.

Two failures illustrate the distinction. With a shared sign vector
$s_{uv}=a_ua_v$, an error supported on $L_{1u1u}=1/32$ for all $u$
has its squared norm multiplied by $d$ for every choice. Conversely,
an arbitrary pair array need not respect a cut separating $u$ and $v$.
For $d=2$ take $T_{iu\ell v}=\ind_{\{i=u\}}\ind_{\{\ell=v\}}$.
Its $01\mid23$ rank is one, yet \eqref{eq:pair} gives
$\diag(s_{11},s_{22})s$, of rank two for
$s=\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$.
Independent vectors on distinct legs avoid both failures.

\paragraph{The benchmark with seven separate cuts.}
Each flattening of $W_d$ has an identity on its constant tuples.
Restricting to that submatrix preserves the lattices and can only
decrease the norm error. Keep just the dimension constraints and
\begin{equation}\label{eq:relax}
 \rho\le\sum_j\prod_{e\in\partial A} r_{je}
 \qquad(\varnothing\ne A\subsetneq V).
\end{equation}
For \eqref{eq:dimensions} the least number of terms in this relaxation
is exactly $\min\{3,\lceil\rho/N\rceil\}$. Indeed, if at most two terms
are used, select one omitted edge per term and extend their union
to a two-edge set. Every such set is a cut boundary, so $\rho\le mN$.
Repeating a full path $\lceil\rho/N\rceil$ times suffices since each
cut crosses an active side. Alternatively take three paths with
distinct omissions. Every two-edge boundary occurs intact in one
path, and the four-edge cut also has capacity at least $N^2\ge d\ge\rho$.
This optimization concerns capacities alone. In particular, when
$\rho>3N$ three paths suffice for \eqref{eq:relax} and cannot suffice
for \eqref{eq:errors}. There is no general interchange of $\min$ and
$\sum$ in these constraints. Section~\ref{sec:context} gives an
analogous separation for actual flattening ranks.

\newpage
\section{Realizing the diagonal}\label{sec:obs}

\paragraph{Abstract labels.}
Divide the $d=NK$ output labels into $K$ blocks of size $N$.
Use one path per block. Put independently summed labels in $[N]$
on its three edges. Each internal vertex checks equality of the
two labels it sees. On success, each vertex outputs the basis vector
at that position in the block, and failed checks give zero. Thus
$\absmin\le K$, with equality when $\eta=0$ by $\rho=d$. For $b=0$,
keeping only $\lceil(1-\eta^2)K\rceil$ blocks gives precisely the minimum
by Section~\ref{sec:matrix}. Block positions need not be observations.

\paragraph{Prescribed observations.}
Let $\Om$ consist of all ordered partitions $w=(U,R,V')$ of $[3k]$
into three $k$-sets. They mark the positions of $(X,Y)=(2,-1),(0,0),(0,1)$,
respectively. The observed words $X,X+Y,X+2Y$ and the difference
$X-Y$ are
\[
 A(w)=2\ind_U,\quad B(w)=\ind_{U\cup V'},\quad C(w)=2\ind_{V'},
 \qquad D(w)=3\ind_U-\ind_{V'} .
\]
There are $d$ words, $D$ is injective, and each observation has $N$
values. We index the output by $D(w)$. The target is the fourfold
diagonal in these labels. The incidence tensor with legs $D,A,B,C$
is a different tensor and is never supplied as an input.

In the model defining $\obsmin$, each term uses a path around the
square, with a rotation allowed from term to term. Its three successive
wires carry the full alphabets of $A,B,C$ in order. A local output
coefficient at $D(w)$ must vanish unless every incident active label
is the corresponding observation of $w$. Other coefficients may be
complex. This explicit support condition rules out arbitrary relabeling
of an unrelated block index.

\begin{proposition}\label{prop:obs}
There is an exact realization with these observations, using zero-one
maps and at most $3K-2$ terms. For all sufficiently large $k$ the
number can be taken at most $K+K^{2/3-1/100}$.
\end{proposition}
\begin{proof}
Form a three-partite hypergraph on the three disjoint alphabets,
with one edge $(A(w),B(w),C(w))$ per word. Every vertex has degree
$K$, since fixing one part of the partition leaves a choice of $k$ out of
$2k$ positions. Every two different vertices lie together in at most
one edge. Two observations recover the whole word, and no edge uses
two vertices in the same part.

Use one term per matching in an edge coloring. For an input basis
element a vertex searches the matching for a word agreeing with all
its incident observations. It outputs $e_{D(w)}$ if one exists and
zero otherwise. A single active label identifies at most one word in
the matching. Thus adjacent vertices that accept must agree, and
connectedness forces all four to agree. Conversely each word occurs
once, on its own triple of independent wire labels. Its color is paid
for by the term count. No difference label is distributed in advance.
The maps only test observations and compute $3\ind_U-\ind_{V'}$
from the recovered partition. The sum has denominator one
and both errors zero.

Each edge meets at most $3(K-1)$ others, so greedy coloring uses at
most $3K-2$ colors, as in \cite[\S4]{square}.

\newpage
The Pippenger--Spencer theorem \cite{ps} gives $(1+o(1))K$ colors
directly. Appendix~\ref{app:nibble} gives a self-contained proof for
these hypergraphs. Uniformity is fixed at three, both extreme degrees equal
$K\to\infty$, and maximum codegree is $1=o(K)$. For the stated
remainder use Kang, K\"uhn, Methuku and Osthus
\cite[Corollary 1.6]{kkmo}. In their notation take uniformity $3$,
vertex count $3N$, degree bound $K$, codegree bound $1$,
$\gamma=\mu=1/2$ and improvement parameter $1/100<1/96$.
The required degree inequality $K\ge\exp(\sqrt{\ln(3N)})$ holds
eventually, since $N\le 2^{3k}$ and $K\ge 4^k/(2k+1)$.
The codegree bound is at most $K^{1-\gamma}$. Their bound on the chromatic index is
\[
 \chi'\ \le\ K+K(K/1)^{-1/3-1/100}=K+K^{2/3-1/100}.\qedhere
\]
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:square}]
The matching construction and Appendix~\ref{app:nibble} give
\[
 F K\le\absmin\le\obsmin\le (1+o(1))K .
\]
Here $F\to1$ since $q\ge1$, $\eta\to0$ and $b/q\to0$. This proves
both asymptotic formulas. The bounds $4^k/(2k+1)\le K\le4^k$ follow by
comparing the largest binomial coefficient with the sum. They give
both logarithmic limits, for which the greedy bound already suffices. The same asymptotics hold for any model
between the matching construction and the three-side condition.
\end{proof}

\section{Finite examples and the denominator}\label{sec:finite}
\paragraph{Six positions.}
For $k=2$ one has $N=15$, $K=6$, $d=90$. We give a direct six-color
construction. On six points the $15$ unordered partitions into pairs
are the perfect matchings of the complete graph. Call a set of five
such matchings covering all $15$ graph edges a factorization.

Each matching $M$ lies in exactly two factorizations. Indeed, each of
its three edges is in two further matchings, with no duplication, so
there are eight choices for a matching $M'$ edge-disjoint from $M$.
Their union is a six-cycle. Its complement consists of two triangles
joined by three corresponding edges. In any factorization of this
complement, no matching uses all three joining edges, since this would
leave two odd cycles. Each matching must use one joining edge, which
forces its other two edges. These three forced matchings partition
the complement. Thus $M,M'$ extend uniquely and there are $8/4=2$
factorizations through $M$, hence $15\cdot 2/5=6$ in total.

Give each factorization one color. For each $M$, use the three cyclic
orders of its pairs in one of its two colors and the three reverse
cyclic orders in the other. Each color sees every pair once in each
position. This partitions all $90$ words into six observation matchings.

Take $(b,q,\eta)=(6,60,1/10)$. Then $\log_2(1+1/\sqrt{99})<1$, so
$F>(99/100)(59/66)>5/6$. Thus both minima are six, while
\eqref{eq:relax} costs three. Both errors can be active. Multiply one
word's coefficient at an internal vertex by $1+2^{60}+2^{-6}$.
On its diagonal entry set $G=-2^{60}$ and $L=-2^{-6}$, with zero
errors elsewhere. We have $\ff L^2=2^{-12}<90/100$,
and the support condition is unchanged.

\newpage
\paragraph{A wider range for the exponent.}
Feng's refinement \cite[\S4.3]{feng} replaces $F$ in the matrix
bound by a positive factor. In Lemma~\ref{lem:atg}, let $P$ project
orthogonally onto $(\ker M)^\perp$. Then
\[
 \ff{P-M}^2=\ff{I_d-M}^2-(d-s)\le \eta^2s .
\]
The kernel already costs $d-s$ in squared error. Hence
$\ff{M'}\le\ff M\le(1+\eta)\sqrt s$. The same determinant gives
\[
 \rho\ge (1-\eta^2)d\,\frac{q-\log_2(1+\eta)}{q+b}.
\]
If $\limsup\eta<1$ and $b/q$ is bounded, the fraction is bounded
away from zero since $q\ge1$. By Theorem~\ref{thm:cuts} and the
greedy construction both minima still have exponent $2/3$.

\paragraph{Finite equality can fail.}
In the abstract model omit one entire block from the exact construction
and take its diagonal as $L$. Then $\eta=K^{-1/2}\to0$ and $m=K-1$.
Multiply a retained block by $1+2^q$ and subtract $2^q$ times that
block through $G$. Both errors are nonzero. For $b=0$ this attains
the exact integer minimum. Thus Theorem~\ref{thm:square} cannot give eventual
equality for all admissible errors.

\paragraph{Why control the denominator?}
The rank-one matrix example in \cite[\S6]{atg} illustrates the role
of denominator growth. Here is a four-leg version. Pair up the $d$
labels, which is possible since $K=2\binom{2k-1}{k-1}$. For each
pair $(a,c)$ put $t=2^q$ and use
\[
 (e_a+t^3e_c)\otimes(e_a+t^{-1}e_c)^{\otimes 3}.
\]
The two diagonal coefficients are one. The seven mixed coefficients
using $e_c$ on the first leg are divisible by $t$ and the seven others
are at most $t^{-1}$. Take the negatives of the former in $G$ and of
the latter in $L$. Distinct pairs have disjoint supports. Grouping
$N$ pairs per path by the same equality checks as for blocks gives
\[
 b=3q,\qquad \ff L^2/d\le 7/(2t^2),\qquad m=K/2 .
\]
As $q\to\infty$ the norm error vanishes. Thus dropping the condition
on $b/q$ altogether can change the leading constant in the abstract
model. We make no claim that the condition is necessary in this form.

\paragraph{The remaining coloring question.}
A single Baranyai factorization partitions all $k$-subsets of $[3k]$
into unordered triples of disjoint sets. This follows, for example,
for $k\ge2$ from Bahmanian \cite[Theorem 1.2]{bah}, taking the complete
$k$-uniform hypergraph on $3k$ vertices with multiplicity one and
$\binom{3k-1}{k-1}$ factors of degree one. For $k=1$ this is immediate. Cyclic orders give one
perfect matching of observations, and reversing them gives a second.
Together these cover $2N$ words, fewer than $NK$ for $k\ge2$.
Obtaining $K$ colors for all $k$ by this method requires further
compatibility between factorizations. We have proved neither general
exact colorability nor its necessity for arbitrary complex local maps
in the observation model.

\paragraph{Scope.}
The result concerns a particular three-atom law and the number of
terms with capped wires. It gives no inequality uniform in the law
of $(X,Y)$ and no improvement to an arithmetic Kakeya bound. The
local decoders can perform exhaustive searches. The term counts make
no assertion about the running time of these searches.

\newpage
\section{Comparison with related results}\label{sec:context}

\paragraph{Even the actual flattenings can pass.}
The separation in Section~\ref{sec:consequences} persists if the test
examines the ranks of a single proposed sum. Take the three paths
with distinct omissions, and treat all local matrix entries as
indeterminates. For each cut some path has two active crossing edges.
Set the other terms to zero, pin all other wires to one label, and
use the two selected wires. If they are disjoint, copying their
labels at both ends gives rank $N^2$. If they meet, inject $d$ chosen
pairs into the $d$ outputs at their common vertex, kill the other
pairs and copy the labels at the two remaining endpoints. Give any
unused vertex a fixed basis output. The cut rank is then $d$.

Consequently for each of the seven cuts there is a $d$-minor polynomial
which is nonzero. Their product is nonzero, hence has a nonzero value
at some integer assignment, since $\Z$ is infinite. This gives one
integer sum passing all seven rank thresholds simultaneously. Whenever
$\rho>3N$, Theorem~\ref{thm:cuts} still excludes such a sum from
\eqref{eq:errors}. The rank test alone has lost the proximity condition.

\paragraph{Exact ranks and local transformations.}
Naslund's diagonal partition-rank lemma \cite[Lemma 11]{nas} gives
an even stronger cut choice for $G=L=0$. Split each term into
rank-one matrices across its cheapest \emph{arbitrary} bipartition.
The resulting partition-rank expression for $W_d$ needs at least $d$
pieces. Related bookkeeping of different partitions appears in
Denker et al.\ \cite[Observation 3]{denker}. Peng
\cite[Theorem 1]{peng} treats exact products of diagonal tensors
with a specified family of partitions. In the present problem
that argument would bound a decomposition of $Z$, while the known
diagonal is $Z+G+L$.

Our terms are local restrictions of graph tensors, allowing
unequal alphabets. In the usual terminology, the subrank of a tensor
is the largest diagonal size obtainable by one restriction
\cite[Definitions 1.1.1, 1.1.5 and 1.1.12]{cvz}. The cut bound
of Cui et al.\ \cite[Corollary 3.7]{cui} concerns a single network.
Vrana and Christandl \cite[Theorem 1 and \S3]{vc} determine an
asymptotic GHZ conversion rate and also discuss two designated parties.
Here the summands can have different missing edges, and the arithmetic
constraints only become available after summation.

\paragraph{Approximation across several cuts.}
Zhu, Ren and Liu \cite[Theorems 2.2 and 7.3]{zrl} study cut budgets
for graph tensor targets, including a fixed Frobenius error. Feng
\cite[(14.1)--(14.2), Theorem 14.3]{feng} allows both errors on
a sum with two prescribed pairings. The target there is
$\ind_{\{i=k\}}\ind_{\{j=\ell\}}$, with two independent shared labels.
Our target has a single common label on all legs. It is this feature
that makes the row correction in \eqref{eq:contract} give $I_d$
for every realization.

\paragraph{The earlier square bound.}
Using the planar spectral estimate \cite[Theorem 1.1]{atg}, the
direct-sum bound in \cite[\S\S2,4]{square} gives
$2\log d\le 2\log m+3\log N+o(n)$ under our vanishing-error
assumptions. As $\log d/n\to\log 3$ and $\log N/n\to\log 3-2/3$
by Stirling's formula, this gives $1-\frac12\log 3$ for the lower
exponent. Theorem~\ref{thm:cuts} retains the location of a missing
side in each term.

\paragraph{The role of random signs.}
Product-vector second moments are standard in unbiased norm estimation
\cite[Lemma 2.1]{bk}. For partition-rank approximation, Barez
\cite[Theorems 2 and 3]{barez} uses adaptive Gaussian contractions to
handle cancellation across cuts. Our sign test keeps both integer
grids, takes the diagonal exactly to an identity matrix and factors
over every separating cut. It needs only a second moment.

\newpage
\appendix
\section{Coloring the observation hypergraph}\label{app:nibble}
We prove the $(1+o(1))K$ upper bound used in Theorem~\ref{thm:square}
without invoking a coloring theorem. This is a special case of the
Pippenger--Spencer theorem \cite{ps}. We use the auxiliary hypergraph
in the proof of \cite[Corollary 1.6]{kkmo} and give the elementary
nibble estimates needed in this size range. Related matching guarantees
hold with much more general weights \cite[Theorem 1.2]{egj}.

\paragraph{Encoding colors by a matching.}
Let $H$ be the observation hypergraph. It is $3$-uniform, $K$-regular
and linear, meaning distinct edges meet in at most one vertex. Both
$3N$ and $NK$ are polynomially bounded in $K$ by the binomial bounds
in Section~\ref{sec:obs}. Make a new hypergraph $J$ with vertex set
$E(H)\sqcup(V(H)\times[K])$ and one edge
\[
 f(e,c)=\{e\}\cup\{(v,c)\mid v\in e\}
              \qquad(e\in E(H),\ c\in[K]).
\]
It is $4$-uniform and $K$-regular. Two different edges with the same
$e$ share only $e$. For different $e$ they meet in at most one
vertex by linearity of $H$. A matching in $J$ is a partial proper
coloring of $H$. For $v\in V(H)$ let $S_v$ consist of the $K$ vertices
$e$ of $J$ with $v\in e$. We seek a matching missing at most $\varepsilon K$
vertices of each $S_v$, for any fixed $0<\varepsilon<1$ and all
sufficiently large $K$. Greedy coloring then finishes with at most
$\lceil 3\varepsilon K\rceil$ fresh colors.

\paragraph{The experiment.}
Fix $0<\delta<1$ and a positive integer $T$, both independent of $K$.
In round $t=0,\ldots,T-1$ put $D_t=K\exp(-3\delta t)$ and
$p=\delta/D_t$. Mark each current edge independently with probability
$p$. Keep for the matching exactly the marked edges meeting no other
marked edge. Delete \emph{all} vertices of marked edges, including
those in collisions, and pass to the induced hypergraph on the
survivors. Kept edges from distinct rounds are disjoint. We count
surviving vertices and those lost to collisions separately.

\paragraph{A concentration estimate.}
For $O(K^2)$ independent bits of parameter $p=O(1/K)$, suppose
changing one bit changes a statistic $X$ by at most four. Reveal
the bits in order. The increments in the successive conditional
expectations have the form $(\xi_i-p)h_i$, with $h_i$ determined by
the past and $|h_i|\le4$, since the two conditional means differ
by at most four. For $|\lambda|\le1/4$ the inequality
$e^z\le1+z+z^2$ for $|z|\le1$ bounds each conditional exponential
moment by $\exp(16p\lambda^2)$, using
$\E[(\xi_i-p)^2]=p(1-p)\le p$. For $a$ bits the tower property gives
\[
 \E\,e^{\lambda(X-\E X)}\le \exp(16ap\lambda^2).
\]
Since $ap=O(K)$, Markov's inequality with $\lambda=\pm K^{-1/2}$ gives
\[
 \Pr\bigl(|X-\E X|>K^{3/4}\bigr)
       \le 2\exp\bigl(-K^{1/4}+O(1)\bigr).
\]

\newpage
\paragraph{One round.}
We show inductively that at the start of round $t$ every remaining
degree is $D_t+o(K)$ and each $S_v$ has $K\exp(-\delta t)+o(K)$
survivors. The assertion holds initially. Condition on the history
up to this round. All asymptotic errors below are uniform over the
vertices and sets. Write $D=D_t$, which is a fixed positive multiple
of $K$ for each of the finitely many rounds.

Each vertex survives with probability $(1-p)^{D+o(K)}=e^{-\delta}+o(1)$.
For a given $S_v$ its survivor count depends on at most $2DK$ marks
for large $K$, and one mark affects at most four vertices. The preceding
estimate gives the next count. For a current vertex $x$, count its
incident edges $f$ for which no marked edge \emph{avoiding} $x$ meets
$f\setminus\{x\}$. If $x$ survives, this count is its new degree.
There are $3D+o(K)$ such potential obstructions per $f$, since the
three other vertices have disjoint lists of incident edges after $f$
is removed. The expected count is
\[
 (D+o(K))(1-p)^{3D+o(K)}=D_{t+1}+o(K).
\]
It depends on $O(K^2)$ marks. One edge avoiding $x$ meets at most
four edges through $x$ by linearity. The same concentration estimate
therefore applies, even before checking whether $x$ survives.
A union bound over polynomially many counts proves the induction
step with probability $1-o(1)$. More explicitly, an initial degree
or count error $O_t(K^{3/4})$ changes a survival probability by
$O_t(K^{-1/4})$, since $p=O_t(K^{-1})$. Thus we can keep all count
errors $O_t(K^{3/4})$ through the fixed number of rounds.

\paragraph{Collisions.}
For a given $S_v$, let $X$ count ordered pairs of distinct intersecting
marked edges, the first meeting the current part of $S_v$. At most
$4X$ of its vertices are deleted without being covered in this round.
There are at most $2DK\cdot 8D$ candidate pairs since the maximum
degree is at most $2D$. Put $\ell=\lceil(\ln K)^2\rceil$. In expanding
$\E X^\ell$, condition successively on the edges in a fixed prefix
of pairs being marked. At most $2\ell$ edges are thus prescribed.
The sum of conditional probabilities for the next pair is at most
\[
 16KD^2p^2+32\ell Dp+4\ell^2\le 20\delta^2K
\]
for large $K$. The contributions have zero, one or two prescribed
edges, respectively. In the middle case there are two positions for
a prescribed edge, at most $2\ell$ choices for it and at most $8D$
neighbors, each still marked with probability $p$. Multiplying the
bound along the expansion gives
$\E X^\ell\le(20\delta^2K)^\ell$. Hence
$\Pr(X>32\delta^2K)\le(5/8)^\ell$, small enough to sum over all
$S_v$ and all rounds.

Together these estimates give a matching missing at most
$(e^{-\delta T}+128T\delta^2+o(1))K$ vertices of each $S_v$.
Take $T=\lceil\delta^{-1}\ln(4/\varepsilon)\rceil$ and then fix
$\delta$ small enough that $128T\delta^2<\varepsilon/4$.
All estimates now apply for large $K$. Letting $\varepsilon$
decrease proves the asserted asymptotic coloring bound.\hfill$\square$

\newpage
\section*{Verification and acknowledgments}
The accompanying Lean development checks the square bound
\eqref{eq:main} via \eqref{eq:pair}, the finite abstract minimum at
$\eta=0$, the asymptotic lower bound and the abstract construction.
It includes a proof of Lemma~\ref{lem:atg}. Theorem~\ref{thm:cuts} in full generality, the observation
claims, the integer formula for positive $\eta$, Feng's refinement and
the finite examples are proved on paper. The author used OpenAI's Codex for mathematical exploration,
proof development, formalization, literature searches and preparation
of the manuscript. This is a preprint. The Lean source, checks and replay instructions are available in the \href{https://github.com/masmt555/sharing-a-difference-on-a-square/tree/f7eb3d839d52c263109c5e6b29687fe2721a1d82/termwise-cuts}{versioned reproducibility package}.

\end{document}